\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\codeurl}{\url{https://github.com/Nth-Research-Collective/research/tree/main/projects/graph-balancing-below-seven-quarters}}
\title{Graph balancing has a polynomial-time $(7/4-10^{-8})$-approximation}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{21 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Jansen and Rohwedder (2019) asked whether a polynomial-time algorithm can beat the $7/4$ approximation ratio for graph balancing.
We give a $(7/4-10^{-8})$-approximation. We change the fractions of a feasible linear program using both the job weight and its fraction.
We match jobs to slots defined by the new fractions. Lean checks the executable rounding algorithm and its exact guarantee for every feasible rational LP input.
\end{abstract}

\section{Result}

In graph balancing, a job is an edge of an undirected multigraph. Its processing time is the same at either endpoint.
A schedule chooses one endpoint for each edge. The makespan is the largest total processing time assigned to a vertex.
Parallel edges are allowed. A loop has only one eligible vertex.
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} gave a polynomial-time $7/4$-approximation and proved hardness below $3/2$.
Jansen and Rohwedder~\cite{jr} proved a configuration-LP integrality gap upper bound of $1.749$ without a polynomial-time construction at that ratio.
Shavit~\cite{shavit} analyzes a different rounding rule for the older relaxation. We do not improve the nonconstructive gap bound or determine the best approximation ratio.

\begin{theorem}\label{thm:main}
There is a polynomial-time $(7/4-10^{-8})$-approximation for graph balancing with nonnegative rational processing times encoded in binary.
\end{theorem}

The algorithm changes fractions before forming slots. It preserves the total fraction of each job, so matching still assigns every job.
It does not preserve each vertex's fractional load. The proof instead controls the largest job weight allowed in each slot.
The main case is a heavy first job and a small positive amount of medium length past the first slot boundary.
Two or more jobs besides the first give a saving in the summed error. A single job is constrained by the LP pair inequality.
Section~\ref{sec:algorithm} defines the algorithm. Section~\ref{sec:proof} proves the slot bound and applies it to the schedule.

\section{Algorithm}\label{sec:algorithm}

Let $p$ denote a job's processing time. The LP returns a time bound $T$ and fractions $x$.
The remap $g_w$ takes a fraction $x$ and gives a length $y$ at normalized weight $w$.
Let $M_v(q)$ denote the length at a vertex $v$ with weight at least $q$.

\noindent\fbox{\begin{minipage}{.94\linewidth}
\textbf{Pseudocode: round graph balancing}\par\smallskip
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item Find a feasible LP point with bound $T$ by threshold enumeration (Section~\ref{sec:lp}).
\item If $T=0$, return any orientation. Otherwise set $w=p/T$ for every job of time $p$ (Section~\ref{sec:lp}).
\item Apply $g_w$ to each endpoint fraction $x$ to form length $y$ (Section~\ref{sec:remap}).
\item Form the slot relation from $y$ and $M_v$ as in \eqref{eq:slot} (Section~\ref{sec:slots}).
\item Match all jobs by augmentation. Orient each job to the vertex of its matched slot (Section~\ref{sec:slots}).
\end{enumerate}
\end{minipage}}

\begin{table}[ht]
\centering
\caption{Inputs, choices, and derived values for the algorithm.}\label{tab:parameters}
\begin{tabular}{@{}llp{6.0cm}@{}}
\toprule
Kind & Symbol & Meaning and value \\
\midrule
Input & $p$ & Nonnegative rational processing time of a job \\
Choice & $k,t,s,e$ & $3/1000$, $35/100000$, $5/10^8$, $1/10^8$ \\
Choice & $1/2,49/100$ & Upper weight cutoffs for medium and small jobs \\
Derived & $T,x$ & Time bound and endpoint fraction from the LP \\
Derived & $w,y$ & $w=p/T$ for $T>0$ and $y=g_w(x)$ \\
Derived & $M_v(q)$ & Sum of lengths at vertex $v$ with weight at least $q$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The LP point}\label{sec:lp}

At a candidate bound $T\ge0$, require $p_i\le T$ for every job $i$.
Use fractions $x_i\in[0,1]$ at each incident vertex, with fractions summing to one per job.
At a loop the fraction is one. At every vertex require
\begin{equation}\label{eq:lp}
 \sum_i p_i x_i\le T,\qquad
 \sum_{2p_i>T} x_i\le1,\qquad
 x_i+x_j\le1\quad (i\ne j,\ p_i+p_j>T).
\end{equation}
These constraints are the feasibility part of $\mathrm{LP}_2$ in Schwartz and Yeheskel~\cite[Section 3.2]{sy}. Every schedule of makespan at most $T$ meets them.

To find a rational point, enumerate zero, the times $p_i$, the values $2p_i$, and the sums $p_i+p_j$ of pairs at a common vertex.
For each enumerated $r\ge\max_i p_i$, use $r$ in the last two tests of \eqref{eq:lp}.
Minimize $T$ with $T\ge r$, the first inequality of \eqref{eq:lp}, and those fixed constraints. Discard infeasible LPs.
Choose the least $T$ returned. If there are no jobs, return the empty schedule without solving an LP.
Let $T^*$ be the optimal makespan. At the greatest enumerated $r\le T^*$ the strict tests agree with those at $T^*$.
Thus the LP at that $r$ admits the optimal orientation and returns $T\le T^*$.
Increasing $r$ to the returned $T$ only removes constraints, so its point is feasible at $T$.
There are polynomially many rational LPs of polynomial size. Use an exact rational polynomial-time LP algorithm~\cite{khachiyan,schrijver}.
If $T=0$, every job has weight zero in the original instance. If $T>0$, divide the times by $T$.

\subsection{The remap}\label{sec:remap}

Call $w>1/2$ big, $49/100<w\le1/2$ medium, and $w\le49/100$ small. All decimal constants below are exact rationals.
Define
\[
 h(x)=\begin{cases}
 0 & x\le .25+t,\\
 2x-.5+s/2 & .25+t<x<.5-s,\\
 .5 & |x-.5|\le s,\\
 2x-.5-s/2 & .5+s<x<.75-t,\\
 1 & x\ge .75-t.
 \end{cases}
\]
For a big job take
\[
 g_w(x)=\begin{cases}
 \min\{h(x),2wx+k(x-.5)\} & x\ge.5,\\
 \max\{h(x),1-2w(1-x)-k(.5-x)\} & x<.5.
 \end{cases}
\]
For a medium job take
\[
 g_w(x)=\begin{cases}
 0 & x\le.05,\\
 1 & x\ge.95,\\
 .5 & |x-.5|\le s,\\
 x+100k(w-.49)(x-.5) & \text{otherwise}.
 \end{cases}
\]
For a small job take $g_w(x)=x$.
The breakpoints and caps give $0\le g_w(x)\le1$, $g_w(0)=0$, and $g_w(1)=1$.
Reflecting the formulas about $x=1/2$ gives $g_w(1-x)=1-g_w(x)$.
Hence the endpoint lengths of a two-choice job sum to one. A loop has length one at its only endpoint.

\subsection{Slots and matching}\label{sec:slots}

Let $n$ be the number of jobs. At a vertex $v$ define $M_v(q)=\sum_{i:w_i\ge q} y_i$ using its local lengths.
Use slots $(v,a)$ for $a=0,\ldots,n-1$. Connect job $i$ to $(v,a)$ exactly when
\begin{equation}\label{eq:slot}
 y_i>0\quad\text{at }v,\qquad a<M_v(w_i).
\end{equation}
For example, consider two weight-$3/4$ jobs of length $1/2$ each, then one weight-$1/4$ job of length $1/2$.
Their first slot has peak $3/4$. The second slot has peak $1/4$, because the high-weight prefix ends exactly at one.

To prove Hall's condition, place each vertex's positive lengths consecutively in nonincreasing weight order.
Divide this list into unit slots. Every job with positive overlap in a slot is adjacent under \eqref{eq:slot}.
For any set of jobs, each job contributes length one and each neighboring slot can receive at most one unit.
Therefore the number of neighboring slots is at least the number of jobs. This uses the slot construction of Shmoys and Tardos~\cite{st}.
The relation \eqref{eq:slot} can also connect a job to an earlier slot. Those extra connections do not change a slot's largest weight.
Indeed, if a positive length job with weight $w$ is adjacent to slot $a$, the sorted prefix of weights at least $w$ extends strictly past $a$.
One of those weights occupies a positive part of the slot. The reverse bound follows because every positive overlap is adjacent.

Start with an empty matching. For each job, search from that job to adjacent slots and from occupied slots to their matched jobs.
If a free slot is reached, reverse the assignments along the path. If none is reached, all reached slots are occupied by distinct reached jobs.
The root is unmatched. The reached jobs would then outnumber their neighboring slots, contrary to Hall's condition.
The schedule uses the vertex of each matched slot. There are polynomially many vertices, job-slot tests, and matching operations.
In the verified implementation each search has at most $n$ steps. Each step scans at most $n$ reached jobs and at most $n$ slots per vertex.
The assignment map stores at most $n^2$ updates across all searches. A lookup scans at most that many updates.
The relation uses only sums of at most $n$ remapped rationals and comparisons. Each remap uses a fixed number of rational operations.
A sum of rationals has a denominator dividing the product of their denominators, so its bit length is polynomial in the input lengths.
The LP solution, normalization, remap, slot relation, and matching therefore take polynomial time in the binary input length.

\section{Peak bound}\label{sec:proof}

Work at one vertex with normalized weights. Let $L$ be the sum of all slot peaks, using zero for an empty slot.
The schedule load at that vertex is at most $L$. In sums over classes, use only jobs of positive length.
Let $z$ be the big length, $V$ the medium length, $P=\sum_{\rm big}wx$, $R=\sum_{\rm medium,small}wy$, and $T_0=\sum_{\rm small}wx$.

\paragraph{Suffix bounds.}
Cut the sorted list after a whole weight class and let $R'$ be the cost of the suffix.
Suppose the slot containing the cut has remaining width $u\in[0,1]$. Its peak is already counted.
Each unit block of the suffix before a later peak costs at least that peak. The first block has width $u$.
If the next peak is at most $q$, the sum of later peaks is at most $R'+(1-u)q$.
If $u>0$, it is also at most $R'/u$. These estimates apply at a boundary with $u=0$ for the additive bound.

\paragraph{Remap estimates.}
At most four medium fractions are at least $.5-s$, and at most two are at least $.95$, by original load.
Below $.95$ a medium length can increase by at most $k/2$ and only when $x\ge .5-s$.
For $x\ge.95$ the plateau at one has length gain at most $.05$.
With $w\le .5$ this gives $P+R\le1+.053$.
If a big job has $w>.75$ and $x>.25+t$, the pair constraint forces every medium fraction below $.75$.
The same calculation gives $P+R\le1+k$. If that big job has $x>.5+s$, it gives $P+R\le1$.

For a big active job below $.5-s$ the remap has $y\le x-k(.5-x)$. In the central band $y=.5$.
Above $.5+s$ the upper cap gives $y\le2wx+k(x-.5)$.
At most one big fraction exceeds $.5+s$ and at most two lie in the band.
Thus for any subset of the big jobs the sum of $y/2-wx$ is at most $k/4+s$.
For $w\ge .75$ the caps do not change $h$ on $[0,1]$.
All three facts follow by testing the displayed branches. In particular the lower cap is at most $x-k(.5-x)$ for $x<.5$.
Below $.5-s$ the other branch either vanishes or is $2x-.5+s/2\le x-k(.5-x)$. This proves the loss for positive length.

If $z=0$, the additive bound at cutoff $.5$ gives $L\le .5+R\le1.553$.

\subsection{Big length above one}\label{sec:two}

Suppose $z>1$. A positive big length requires $x>k/4$ by the low-branch loss.
If no fraction exceeds $.5+s$, then each big length is at most $.5$, so at least three jobs are active.
With no central fraction, all lose length and $z\le1$.
With a central fraction, every other active fraction is at most $.5+s-k/4<.5-k/5$ by the big fraction budget and a third active job.
The loss of any one of these jobs exceeds the central gain of at most $s$. Again $z\le1$.
Therefore some job $j$ has fraction $\alpha>.5+s$. Write $y=y_j$.

Every other active big job $i$ has $x_i<.5-s$. If its length is $h(x_i)>0$, then $x_i>.25+t$ and $\alpha<.75-t$.
The two sloping formulas bound $z$ by
\[
 (2\alpha-.5-s/2)+(2x_i-.5+s/2)+2(1-\alpha-x_i)=1,
\]
a contradiction. Thus $y_i=1-2w_i(1-x_i)-k(.5-x_i)$. The remaining lengths are at most their original fractions.
Charging these lengths at $2w_i x$ gives $z\le y+1-2w_i\alpha-k(\alpha-.5)$.
Since $y\le2w_j\alpha+k(\alpha-.5)$, job $j$ has strictly greater weight than each other active big job. Set $b=w_j$.

Set $D=z-1$. We have $0<D\le y-\alpha\le.25+t$: use the upper slope below $.75-t$ and $y\le1$ above it.
Thus the second slot has big peak $m$. Its peak job is distinct from $j$, since $y\le1$ and $j$ has uniquely greatest weight.
Apply the exact lower cap to this job and use $wx\ge y/2$ for other big jobs besides $j$. This gives
\[
 P\ge b\alpha+(z-y)/2+m-.5+(k/2)(\alpha-.5).
\]
The scaled suffix bound gives $L\le b+m+R/(1-D)$. Subtract $1-P$ from $(1.75-b-m)(1-D)$.
The result is at least
\[
 .75-b(1-\alpha)-y/2+(b+m-1.25)D+(k/2)(\alpha-.5).
\]
The terms other than the $D$ term sum to at least $(1-b)/4+s/4$.
Below $.75-t$, use $y\le 2\alpha-.5-s/2$ and $1-\alpha\ge1/4$.
At or above $.75-t$, use $y\le1$, $b\le1$, and $(k/2)(.25-t)>t+s/4$.
For $b>.75$ the $D$ term is nonnegative and $R\le1-P$. For $b\le.75$ the lower bound is at least $1/16-t/4$.
Indeed $m>.5$, $D\le.25+t$, and $(1-b)/4+(b-.75)(.25+t)\ge1/16-t/4$ since $b>.5$.
Both cases leave more than $e(1-D)$ after accounting for their respective tail errors of zero and $.053$. Hence $L\le1.75-e$.

\subsection{Big length at most one}\label{sec:one}

Suppose $0<z\le1$. Let the first job have weight $b$, fraction $\alpha$, and length $y$. The additive suffix bound gives $L\le b+z/2+R$.
The bound on the other big jobs yields
\begin{equation}\label{eq:one}
 L\le1+b(1-\alpha)+y/2+k/4+s+.053.
\end{equation}
For every positive big length, $b(1-\alpha)+y/2\le .5+b/4+t$.
The lower cap gives at most $.5$. Otherwise use $y\le h(\alpha)$.
The sloping branches give at most $.75-(1-b)(1-\alpha)+s/4$, and the central branch uses $\alpha\ge .5-s$.
The top branch gives at most $.5+b(.25+t)$. These bounds give the stated head estimate.
For $b\le.75$ this proves the result from \eqref{eq:one}. For $.75<b\le.9$ use $y=h(\alpha)>0$ and replace $.053$ by $k$.

Now let $b>.9$. Then $y=h(\alpha)>2t$ and $\alpha>.25+t$. Define $A=.75-b(1-\alpha)-y/2$.
The head estimate gives $A\ge-t$. Below $\alpha=.75-t$ the slope and central formulas give $A\ge-s$.
For $.5+s<\alpha<.75-t$ they give $A\ge s/4$.
The same branches give $y/2-b\alpha\le-.175+t$: the maximum on either sloping interval is at its upper endpoint, and the top branch starts at $.75-t$.
Using $P+R\le1+k$ and the big error bound on the other jobs gives
\begin{equation}\label{eq:heavy}
 b+z/2+R\le1.75-A+2k,\qquad R\le.84-z/2.
\end{equation}

\paragraph{No medium overhang.}
If $z+V\le1$, use the additive suffix bound at cutoff $.49$ to get $L\le b+.49(z+V)+T_0$.
Each big job except the head pays for $.49y$ from its original cost: use the low loss, the plateau, or the upper cap in its respective branch.
For the upper cap, $.49k\le .02w$ absorbs the added length. Each medium job outside the central band also pays from its original cost.
Indeed $x<.75$ and any increase is at most $100k(w-.49)x$, which costs less than $(w-.49)x$ at rate $.49$.
The central medium jobs add at most $4\cdot .49s\le2s$.
Consequently $L\le 1.75-A-.01y+2s$. Below the top head branch use $A\ge-s$ and $y>2t$.
On the top branch use $y=1$ and $A\ge-t$. Both imply $L\le1.75-e$.

\paragraph{Positive medium overhang.}
Let $E=z+V-1>0$ and let $m\in(.49,.5]$ be the second peak.
Let $D_m$ be the medium length at weights strictly below $m$.
The inclusive mass at $m$ exceeds one, so $D_m<E$. Charging the remaining medium length at rate $m$ gives
\begin{equation}\label{eq:mediumcharge}
 R\ge T_0+mV-(m-.49)D_m\ge T_0+m(1-z)+.49E.
\end{equation}
Together with \eqref{eq:heavy} this gives $T_0\le .35-.49E$, hence $E<1$.
The scaled suffix bound gives $L\le b+m+T_0/(1-E)$. Since $T_0/(1-E)\le.35$, we have $T_0/(1-E)\le T_0+.35E$.
Use \eqref{eq:mediumcharge} and $m\le.5$ to obtain $L\le b+z/2+R-.14E$.
For $E\ge .048$, \eqref{eq:heavy} and $A\ge-t$ give $L\le1.75-e$.

\paragraph{Critical overhang.}
Suppose $0<E<.048$. Each positive medium length exceeds $.048$ by the remap formula. Thus $D_m<E$ forces $D_m=0$.
Also $\alpha<.75-t$: otherwise $y=z=1$ and $V=E$, smaller than any positive medium length.
Let $I$ be the active big and medium jobs other than the head. For big jobs put $(a_i,c_i)=(2w_ix_i,.5)$ and for medium jobs put $(a_i,c_i)=(x_i,w_i)$.
Set $S=\sum_{i\in I}(y_i-a_i)$, $F=\sum_{i\in I}(c_i-m)a_i$, and $\beta=100k(m-.49)$.
Here $F\ge0$ and $\sum_{i\in I}a_i=1+E-y-S$.
The per-job error obeys
\[
 y_i-a_i\le100k(c_i-.49)(a_i-.5)+2s\,\mathbf{1}_{\{|x_i-.5|\le s\}}.
\]
For medium jobs this follows from their remap, since $x_i<.75$ excludes the top plateau. For big jobs use $a_i\ge x_i$ and coefficient $k$.
Use the low loss below the band and the upper cap above it. The band error covers $y_i=.5$.
Expand $100k(c_i-.49)$ as $\beta+100k(c_i-m)$ and use $(c_i-m)(a_i-.5)\le(c_i-m)a_i$.
At most six jobs are in the central band. Summing gives
\begin{equation}\label{eq:agg}
 (1+\beta)S\le \beta(1+E-y-|I|/2)+100k F+12s.
\end{equation}
If $L>1.75-e$, the scaled suffix bound gives $T_0>(1.75-b-m-e)(1-E)$.
Substitute this in the original-cost bound $b\alpha+m(1+E-y-S)+F+T_0\le1$ to get
\begin{equation}\label{eq:contradiction}
 A+(.5-m)y+F-mS+(b+2m-1.75)E<e.
\end{equation}
For $|I|\ge2$, multiply \eqref{eq:agg} by $\lambda=m/(1+\beta)$, which lies in $[.245,.5]$.
With $A\ge-s$, the left side of \eqref{eq:contradiction} is at least
\[
 -7s+(.5-m+\lambda\beta)y+(1-100k\lambda)F+(b+2m-1.75-\lambda\beta)E.
\]
The coefficients of $F$ and $E$ are nonnegative because $\lambda\le.5$, $\beta\le k$, $b>.9$, and $m>.49$.
The coefficient of $y$ is at least $.5-m+.245\beta$. This affine function of $m$ is at least $k/5$ at both endpoints of $[.49,.5]$.
Then $y>2t$ gives a lower bound greater than $e$, a contradiction.

If $|I|=1$, the only other job is medium. Write its fraction as $x$ and put $p=1-\alpha$. The pair constraint gives $x\le p$.
The crossing requires $g_m(x)>1-y=h(p)$.
If $.5-s\le p\le.5+s$, the medium remap at $x\le p$ is at most $.5=h(p)$.
If $.5+s<p<.75-t$, then $g_m(x)\le p+k(p-.5)<2p-.5-s/2=h(p)$.
Here $p<.75-t$ follows from $\alpha>.25+t$. Thus $p<.5-s$, so $S\le0$ and $A\ge s/4$.
All other terms in \eqref{eq:contradiction} are nonnegative. Since $s/4>e$, this is another contradiction.
The case $|I|=0$ cannot occur because $E>0$ and $y\le1$.

This proves $L\le1.75-e$ in every case. Apply it at each vertex and multiply by $T\le T^*$ to obtain Theorem~\ref{thm:main}.

\section{Lean verification}\label{sec:verification}

The code is at \codeurl. The replay starts with \texttt{lean/Challenge.lean}, which fixes the feasible-point input and target.
It then builds \texttt{lean/Rounding.lean}, \texttt{lean/Solution.lean}, and their dependencies.
The definition \texttt{GraphBalancing.round} returns an orientation, with one allowed endpoint choice per job.
The theorem \texttt{Solution.round\_correct} checks every vertex's load for all feasible rational inputs, including $T=0$.
The theorem \texttt{Solution.answer} inhabits the frozen proposition \texttt{Challenge.frozen}.
The file \texttt{lean/FinalCheck.lean} checks that type with a fresh import and computes a small feasible example.

From the code directory, run the following commands with Git, Elan, and Python 3.11 or later installed.
\begin{verbatim}
(cd lean && lake update && lake exe cache get)
python3 verify.py
\end{verbatim}
This uses Lean 4.34.1 and the Mathlib revision pinned in \texttt{lean/lakefile.toml}.
The verifier checks the frozen hash and prints the axioms of the two exported theorems.
The axiom list is \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry} or \texttt{native\_decide}.
Lean checks normalization, the rational remap, Hall's condition, the executable augmenting matcher, and the peak bound in all cases.
Lean does not check the LP search, the existence of a polynomial-time LP solver, or the bit complexity arguments of Section~\ref{sec:algorithm}.

\paragraph{Research-system disclosure.}
Beyond, operated by Nth Research Collective, assisted in developing the proof, formalization, and manuscript.
The author takes responsibility for the result and the text.

\end{document}